\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\hypersetup{pdftitle={An asymptotic formula and an explicit positivity bound for the theta arithmetic sum},pdfauthor={Robert Renneson}}
\title{An asymptotic formula and an explicit positivity bound for the theta arithmetic sum}
\author{Robert Renneson\thanks{I initiated and directed this project. Claude Fable 5.1 (Anthropic) assisted with the mathematical analysis, early drafts, and review. GPT-6 Astra (OpenAI) helped develop the proofs, formalized both theorems in Lean~4, and drafted this manuscript.}}
\date{30 November 2026}
\begin{document}
\pdfbookmark[0]{An asymptotic formula and an explicit positivity bound for the theta arithmetic sum}{title}
\maketitle\vspace{-1em}
\begin{abstract}
For an odd prime $p$, let $S(p)$ be the sum of $(-1)^{j+1+\lfloor hj/p\rfloor}$ over $1\le h,j<p$. Berndt, Bhat, Meyer, Xie and Zaharescu conjectured that $S(p)>0$ for every prime $p>5$ and proposed upper and lower bounds for its growth. We prove that $S(p)=\tfrac12 p\log p+O\bigl(p(\log p)^{3/4}(\log\log p)^2\bigr)$ as $p$ tends to infinity through primes. This proves their growth conjecture. We also prove that $S(p)>\tfrac25p\log p$ for every prime with $\log\log p\ge250$. Both proofs begin with a cotangent identity and a decomposition into digamma sums. For the explicit bound we select two prime factors from the denominator of a reciprocal exponential sum and transfer cancellation to the parity sign in the original sum. Both theorems are formalized in Lean 4. Positivity for every prime greater than five remains open.
\end{abstract}


\section{Statement and scope}
Berndt, Bhat, Meyer, Xie and Zaharescu \cite{bbmxz} study the arithmetic sum

\begin{equation*}S(k)=\sum_{h=1}^{k-1}\;\sum_{j=1}^{k-1}(-1)^{j+1+\lfloor hj/k\rfloor}.\tag{1}\end{equation*}
Their Conjecture 1.1 asks whether $S(p)>0$ for every prime $p>5$. We give the leading term of $S(p)$ and a range in which it exceeds four fifths of that leading term. All logarithms are natural, and limits in $p$ are along primes.

\textbf{Theorem A.} As $p$ tends to infinity through primes,

\begin{equation*}S(p)=\frac12 p\log p+O\!\left(p(\log p)^{3/4}(\log\log p)^2\right).\tag{2}\end{equation*}
The implied constant is absolute.

\noindent\textbf{Theorem B.} For every prime $p$ with $\log\log p\ge250$,
\[
                         S(p)>\tfrac25\,p\log p .
\]
In particular every possible exception to positivity above five lies below $\exp(\exp(250))$.

\textbf{Corollary 1.} We have $S(p)\sim\frac12 p\log p$ and $S(p)/p\longrightarrow+\infty$. For every real $C$, the inequality $S(p)>Cp$ holds for all sufficiently large primes.

\textbf{Corollary 2.} For every $C_1,C_2,\varepsilon>0$, there is a threshold beyond which every prime satisfies

\begin{equation*}C_1p<S(p)<C_2p^{1+\varepsilon}.\tag{3}\end{equation*}
This is Conjecture 3.3 of \cite{bbmxz}. Theorem B gives a numerical starting point for positivity. The interval below that point is far too large for a direct check of every remaining prime.

\textit{Proof of the corollaries.} The relative error in (2) is $O((\log p)^{-1/4}(\log\log p)^2)$, which tends to zero. Also $\log p=o(p^\varepsilon)$ for every $\varepsilon>0$. These facts give both conclusions.

Sections 2--6 prove Theorem A. Section 7 describes the proofs of its exponential-sum inputs. Section~\ref{sec:effective} proves Theorem B by keeping the common finite reduction and replacing the short reciprocal estimate with one that has explicit constants. Section~\ref{sec:verification} identifies the formal theorems and gives reproduction instructions.

\subsection{Relation to earlier work}
The sum is connected to classical Hardy and Dedekind sums. For an odd prime $p$ and odd $1\leq j<p$, put $F_p(j)=\sum_{h=1}^{p-1}(-1)^{\lfloor hj/p\rfloor}$. The elementary Hardy-sum identity is $F_p(j)=8s(j,2p)-4s(j,p)$, where $s(a,q)$ denotes the classical Dedekind sum; moreover, $S(p)=\sum_{j\ {\rm odd},\,1\leq j<p}F_p(j)$. Thus sums over a restricted numerator range at a fixed denominator are relevant. These identities are recorded in the companion formalization and are not claimed as new.

Minelli, Sourmelidis and Technau \cite[Theorem 2.1]{minelli} prove an asymptotic formula for the average of Dedekind sums over reduced fractions in $[0,1/2)$ with denominators up to $Q$, resolving Ito's conjecture in that averaged setting. That theorem averages over many denominators and does not by itself supply the estimate in (2) for each sufficiently large prime. BBMXZ \cite[Theorem 6.3]{bbmxz} give a lower bound with leading term $-p^2/4$ and a contribution $\frac12p\log p$; the bound is negative for large $p$ and does not establish eventual positivity.

Theorem A identifies the leading coefficient and yields both inequalities of \cite[Conjecture 3.3]{bbmxz}. Its error term comes from a short reciprocal-sum estimate and an averaged divisor-energy bound within a fixed prime modulus. The accompanying formalization checks the original floor-sum statement and its analytic inputs.

\subsection{Numerical illustration}
Direct evaluation of the integer sum (1) gives the values in Table~\ref{tab:numerical}. The last column subtracts the main term in (2) after division by $p$ and is rounded to six decimal places.

\begin{table}[!ht]
\centering
\caption{Direct values of the theta arithmetic sum and its normalized remainder.}\label{tab:numerical}
\begin{tabular}{rrr}
\toprule
$p$ & $S(p)$ & $S(p)/p-\frac12\log p$\\
\midrule
101 & 268 & 0.345905\\
211 & 802 & 1.125019\\
1009 & 4408 & 0.910324\\
\bottomrule
\end{tabular}
\end{table}

\section{Reduction to a weighted fluctuation}
\subsection{Signs and the cotangent identity}
Fix an odd prime $p$ and write $\mathcal O_p=\{1,3,\ldots,p-2\}$. For an integer $a$, let $[a]_q$ be its least nonnegative residue modulo $q$, and put $\lambda_p(a)=(-1)^{[a]_p}$. An inverse without a displayed modulus is taken modulo $p$. Define

\begin{equation*}E_p(u,n)=-\lambda_p(un^{-1})\qquad(u,n\in\mathcal O_p).\tag{4}\end{equation*}
\textbf{Lemma 2.} For every odd prime $p$,

\begin{equation*}S(p)=2\sum_{h,j\in\mathcal O_p}(-1)^{\lfloor hj/p\rfloor}\tag{5}\end{equation*}
\begin{equation*}=\frac2p\sum_{u,n\in\mathcal O_p}E_p(u,n)\cot\frac{\pi u}{2p}\cot\frac{\pi n}{2p}.\tag{6}\end{equation*}
\textit{Proof.} Since $p$ does not divide $hj$, replacing $h$ by $p-h$ changes $\lfloor hj/p\rfloor$ into $j-1-\lfloor hj/p\rfloor$. The terms cancel when $j$ is even and agree when $j$ is odd. In the latter case exactly one of $h,p-h$ is odd. This proves (5).

Let $q$ be the odd function of period $2p$ that is $1$ on the integers from $1$ to $p-1$, is $-1$ from $p+1$ to $2p-1$, and vanishes at $0,p$. Finite sine orthogonality and a geometric sum give

\begin{equation*}q(r)=\frac2p\sum_{\nu\in\mathcal O_p}\cot\frac{\pi\nu}{2p}\sin\frac{\pi\nu r}{p}.\tag{7}\end{equation*}
For odd $a$ not divisible by $p$, the same geometric sum gives $\sum_{h\in\mathcal O_p}\sin(\pi ah/p)=\frac12\cot(\pi a/(2p))$. Substitute (7) in (5). Multiplication by an odd $\nu$ permutes the pairs $\{u,2p-u\}$ modulo $2p$, with $u\in\mathcal O_p$. The resulting cotangent sign is positive exactly when $[u\nu^{-1}]_p$ is odd. It is therefore $E_p(u,\nu)$, which proves (6).

For odd $3\leq n<p$, set $c_n=[-p^{-1}]_n$, and for odd $v$ set $\epsilon_n(v)=(-1)^{[vc_n]_n}$. For $n=1$, set $\epsilon_1(v)=1$. The odd residues in one period of length $2n$ represent every residue modulo $n$ once. Consequently,

\begin{equation*}\epsilon_n(v+2n)=\epsilon_n(v),\qquad \sum_{\substack{1\leq v<2n\\v\ {\rm odd}}}\epsilon_n(v)=1.\tag{8}\end{equation*}
The centered signs $\epsilon_n(v)-1/n$ have zero period sum. Their positive values in one period add to $(n^2-1)/(2n)$, as do the absolute values of their negative values. Thus their sum over any run of consecutive odd integers has absolute value at most $(n^2-1)/(2n)$.

The inverse of $n$ modulo $p$ has representative $(1+c_np)/n$. Write $vc_n=an+s$, where $0\leq s<n$. Then $vn^*=ap+(v+sp)/n$. For odd $v<p$, the second term is an integer strictly between $0$ and $p$ and has parity $1+s$. Hence

\begin{equation*}\epsilon_n(v)=-\lambda_p(vn^{-1})\quad(v<p),\qquad E_p(u,n)=\epsilon_n(u).\tag{9}\end{equation*}
The first equality also holds for odd $v<2n$ with $v\ne p$. Indeed, if $v>p$ the only possible obstruction would have $s=n-1$, which implies $v\equiv p$ modulo $2n$ and is impossible in this range. At the exceptional numerator $v=p<2n$, one has $\epsilon_n(p)=1$.

\subsection{The digamma row identity}
Let $\psi$ be the digamma function and $\gamma$ Euler's constant. We use the elementary series and recurrence \cite{nist}

\begin{equation*}\psi(y)=-\gamma-\frac1y+\theta(y),\qquad \theta(y)=\sum_{k\geq1}\frac{y}{k(k+y)},\tag{10}\end{equation*}
\begin{equation*}\psi(y+1)=\psi(y)+\frac1y,\qquad \psi(1/2)=-\gamma-2\log2.\tag{11}\end{equation*}
On $[0,1]$, both $\theta(y)$ and $w(y)=y\theta(y)$ are increasing from $0$ to $1$, and $\theta(y)\leq(\pi^2/6)y$. These statements follow term by term from (10). We also use $\psi(t)=\log t+O(1/t)$ as $t$ tends to infinity, uniformly after a bounded positive shift.

Put $\mu=\gamma/2+\log2$ and define

\begin{equation*}\Psi_n=-\frac1{2n}\sum_{\substack{1\leq v<2n\\v\ {\rm odd}}}\epsilon_n(v)\psi(v/(2n)),\qquad f_n=\frac{\Psi_n}{n},\tag{12}\end{equation*}
\begin{equation*}\Phi(p)=\sum_{\substack{3\leq n<p\\n\ {\rm odd}}}f_n,\quad D(p)=\sum_{u,n\in\mathcal O_p}\frac{E_p(u,n)}{un}.\tag{13}\end{equation*}
For a fixed $n\in\mathcal O_p$, grouping a harmonic sum by its odd residues modulo $2n$ gives

\begin{equation*}\sum_{\substack{u<2nJ\\u\ {\rm odd}}}\frac{\epsilon_n(u)}u
=\frac1{2n}\sum_{\substack{v<2n\\v\ {\rm odd}}}\epsilon_n(v)\bigl(\psi(J+v/(2n))-\psi(v/(2n))\bigr).\tag{14}\end{equation*}
By (8), the right side equals $(\log J)/(2n)+\Psi_n+o(1)$. The centered periodic signs have bounded partial sums, so their harmonic series converges. Define

\begin{equation*}W_n=\sum_{\substack{u\geq p\\u\ {\rm odd}}}\frac{\epsilon_n(u)-1/n}{u},\qquad
|W_n|\leq\frac{n^2-1}{2np}.\tag{15}\end{equation*}
The bound follows by Abel summation. If $H_p=\sum_{n\in\mathcal O_p}1/n$ and $\eta_p=H_p-\frac12\log p-(\gamma+\log2)/2$, comparison with the ordinary odd harmonic sum yields

\begin{equation*}\sum_{u\in\mathcal O_p}\frac{\epsilon_n(u)}u
=\frac1{2n}\log\frac p{2n}+\Psi_n+\frac{\eta_p}{n}-W_n.\tag{16}\end{equation*}
Here $\eta_p=O(1/p)$. Multiply (16) by $1/n$ and sum over $n$. Since $\Psi_1=\mu$ and $\sum W_n/n=O(1)$ by (15),

\begin{equation*}D(p)=M(p)+\mu+\Phi(p)+O(1),\qquad M(p)=\frac12\sum_{n\in\mathcal O_p}\frac{\log(p/(2n))}{n^2}.\tag{17}\end{equation*}
The identity $\sum_{n\geq1,\ n\ {\rm odd}}n^{-2}=\pi^2/8$, together with convergence of $\sum(\log n)/n^2$, gives $M(p)=(\pi^2/16)\log p+O(1)$. In particular, the exact value of the bounded constant in (17) is not needed.

\subsection{Replacing cotangents by reciprocals}
Define $b_n=(\pi/(2p))\cot(\pi n/(2p))$, $h_n=1/n$, and $d_n=h_n-b_n$ on $\mathcal O_p$. The function $d(t)=1/t-(\pi/2)\cot(\pi t/2)$ increases from $0$ to $1$ on $[0,1]$. Consequently $0<d_n<1/p$. Also $\Delta_p=\sum d_n=O(1)$, since integration gives $\int_0^1d(t)\,dt=\log(\pi/2)$. Moreover $\sum b_n=O(\log p)$.

Section 3 proves that every odd-interval sum of $\lambda_p(un^{-1})$, for a nonzero twist $u$, is $O(\sqrt p(\log p)^2)$. Apply Abel summation first to the increasing weights $d_n$ in the denominator variable. It gives

\begin{equation*}|b^{\mathsf T}E_pd|\ll p^{-1/2}(\log p)^3.\tag{18}\end{equation*}
In the other variable, (8) and the centered partial-sum bound give $\sum_u d_uE_p(u,n)=\Delta_p/n+O(n/p)$. Therefore $d^{\mathsf T}E_ph=O(1)$. The exact matrix identity

\begin{equation*}b^{\mathsf T}E_pb-h^{\mathsf T}E_ph=-b^{\mathsf T}E_pd-d^{\mathsf T}E_ph\tag{19}\end{equation*}
and (6), (17) establish the reduction

\begin{equation*}\frac{\pi^2}{8}\frac{S(p)}p=\frac{\pi^2}{16}\log p+\Phi(p)+O(1).\tag{20}\end{equation*}
All bounds in this reduction are uniform in the prime $p$. To prove Theorem A it now suffices to show $\Phi(p)=O((\log p)^{3/4}(\log\log p)^2)$.

\section{Exponential-sum estimates and cutoffs}
\subsection{The two analytic estimates}
Write $e(t)=\exp(2\pi it)$ and $e_p(t)=e(t/p)$. We use the complete Kloosterman estimate of Weil \cite{weil}, following the exposition in G. Harcos's online notes\footnote{G. Harcos, \textit{Weil's bound for Kloosterman sums}, \url{https://www.renyi.hu/~gharcos/weil.pdf}. Accessed 23 October 2026.}, in the form

\begin{equation*}\left|\sum_{z\in\mathbb F_p^\times}e_p(az+bz^{-1})\right|\leq2\sqrt p
\qquad(a,b\ne0).\tag{21}\end{equation*}
If exactly one of $a,b$ is zero, the sum is $-1$. The second estimate is the following restricted form of Bourgain--Garaev \cite[Theorem 16]{bourgain-garaev}. There are absolute constants $C_{\rm BG}\geq1$ and $p_{\rm BG}$ such that, for primes $p\geq p_{\rm BG}$ and nonzero $a$,

\begin{equation*}\left|\sum_{1\leq n\leq T}e_p(an^{-1})\right|
\leq C_{\rm BG}\frac{(\log\log p)^3\log p}{(\log T)^{3/2}}T,\tag{22}\end{equation*}
whenever the integer $T$ satisfies

\begin{equation*}2\leq T\leq\sqrt p,\qquad \log T\geq(\log p)^{3/4}-\log2.\tag{23}\end{equation*}
The proof of Theorem A uses (22) only in the range (23). There is no need to interpret a short-length endpoint outside this range. Section 7 describes the complete formal proofs of (21) and (22)--(23); neither remains an assumption in the final Lean theorem.

For later use, finite Fourier expansion of parity gives $\widehat\lambda_p(0)=1/p$ and $\widehat\lambda_p(t)=2/(p(1+e_p(-t)))$. Hence $\sum_{t\ne0}|\widehat\lambda_p(t)|\ll\log p$. An interval indicator on $\mathbb F_p$ also has Fourier coefficient sum $O(\log p)$, by the geometric-sum bound. Writing odd integers as $n=2j+1$ and completing with (21) therefore yields

\begin{equation*}\left|\sum_{\substack{n\in I,\ n\ {\rm odd}\\p\nmid n}}\lambda_p(vn^{-1})\right|
\ll\sqrt p(\log p)^2\qquad(p\nmid v),\tag{24}\end{equation*}
for any interval $I$ of at most $2p$ consecutive integers. In this completion the zero frequency is evaluated directly, and (21) is used only with both parameters nonzero. This proves the estimate used in (18).

\subsection{Splitting the fluctuation}
Set $x=\log p$ and $\ell=\log x$. For all sufficiently large $p$, choose

\begin{equation*}U=\sqrt p\,x^4,\quad B=2^{\lceil32\ell^2/\log2\rceil},\quad Z=B^2,\quad
r=\lceil16\ell\rceil,\quad Y=2^{\lceil x^{3/4}/\log2\rceil}.\tag{25}\end{equation*}
These parameters satisfy $4\leq Z\leq Y\leq\sqrt p/2<U<p/2$. We split $\Phi$ over $3\leq n\leq Z$, $Z<n\leq U$, and $U<n<p$, always restricting to odd integers. These portions are called the head, middle, and tail.

Substituting (10) in (12), and using (8), gives the exact identity

\begin{equation*}f_n=\frac1n\sum_{\substack{v<2n\\v\ {\rm odd}}}\frac{\epsilon_n(v)}v
+\frac{\gamma}{2n^2}
-\frac1{2n^2}\sum_{\substack{v<2n\\v\ {\rm odd}}}\epsilon_n(v)\theta(v/(2n)).\tag{26}\end{equation*}
Separate the numerator sums at $v=B$. Define the small-numerator pole contribution

\begin{equation*}T_{\rm small}=\sum_{\substack{Z<n\leq U\\n\ {\rm odd}}}\frac1n
\sum_{\substack{v\leq B\\v\ {\rm odd}}}\frac{\epsilon_n(v)}v.\tag{27}\end{equation*}
The next two sections show $T_{\rm small}=O(\ell^2x^{3/4})$ and $\Phi_{\rm mid}-T_{\rm small}=O(1/x)$. The head and tail admit simpler bounds.

First, $\psi$ is negative on $(0,1]$. The digamma multiplication formula, or its derivation by grouping (10) into residue classes, gives $\sum_{\substack{v<2n\\v\ {\rm odd}}}\psi(v/(2n))=n(\psi(1/2)-\log n)$. Thus

\begin{equation*}|f_n|\leq\frac{\mu+\frac12\log n}{n},\qquad |\Phi_{\rm head}|\ll(\log Z)^2\ll\ell^4.\tag{28}\end{equation*}
For the tail, (9) rewrites $f_n$ as a weighted sum of $\lambda_p(vn^{-1})$ for $v<2n$, with the single exceptional numerator $v=p$ separated. For each fixed $v\ne p$, interchange the sums and apply (24) and Abel summation in $n>A_v=\max(U,v/2)$. The decomposition (10) bounds the total variation of the weight by

\begin{equation*}\frac1{vA_v}+\frac{\gamma+1}{2A_v^2}.\tag{29}\end{equation*}
Summing (29) over odd $v<2p$ gives $O(\log(2U)/U)$. The exceptional numerator contributes $O(1/p)$ because $p/(2n)\in(1/2,1)$ there and $-\psi(p/(2n))\leq2\mu$. Therefore

\begin{equation*}|\Phi_{\rm tail}|\ll\frac{\sqrt p(\log p)^2\log(2U)}U+\frac1p\ll\frac1x.\tag{30}\end{equation*}
This use of (24) never includes a zero twist.

\section{The small numerators}
\subsection{Parity as a half-interval condition}
For nonzero $v$ modulo $p$, put $k=v2^{-1}$ in $\mathbb F_p$. A nonzero residue is even precisely when halving it modulo $p$ gives a representative below $p/2$. Consequently,

\begin{equation*}\lambda_p(vn^{-1})=2\,\mathbf{1}_{[0,1/2)}\!\left(\frac{[kn^{-1}]_p}{p}\right)-1.\tag{31}\end{equation*}
We use the cubic discrepancy estimate proved in Section 5.1. For $L$ points $y_j\in[0,1)$, put $\Sigma_h=\sum_j e(hy_j)$. If $|\Sigma_h|\leq M$ for $1\leq h\leq(p-1)/2$, then

\begin{equation*}\left|\sum_j(2\mathbf{1}_{[0,1/2)}(y_j)-1)\right|^3
\leq54L\left(M^2+\frac{L^2}{p}\right).\tag{32}\end{equation*}
Indeed, the inverse-square spectral energy is at most $2M^2+2L^2/p$: use $\sum_{h\geq1}h^{-2}=\pi^2/6<2$ and the assumed bound below $p/2$. For the tail, put $m=(p+1)/2$ and use $|\Sigma_h|\leq L$ together with the telescoping comparison

\begin{equation*}\sum_{h=m}^{\infty}\frac1{h^2}
<\sum_{h=m}^{\infty}\left(\frac1{h-\frac12}-\frac1{h+\frac12}\right)
=\frac1{m-\frac12}=\frac2p.\end{equation*}
Cubing (37) and using $C_*<3$ now gives (32), with its stated constant 54 unchanged. This is the square-energy transfer used by the Lean proof.

\subsection{A dyadic row bound}
Let $N$ be a power of two, $Y\leq N$, and $2N\leq\sqrt p$. For any subinterval $(T_1,T_2]\subset(N,2N]$ and any nonzero $v$, we claim

\begin{equation*}\left|\sum_{\substack{T_1<n\leq T_2\\n\ {\rm odd}}}\frac{\lambda_p(vn^{-1})}{n}\right|
\ll\frac{x^{2/3}\ell^2}{\log N}.\tag{33}\end{equation*}
Apply (32) to the points in (31), for each initial subinterval of $(T_1,T_2]$. For a frequency $h$ not divisible by $p$, remove the even integers from the exponential sum. With $\Sigma(T;a)=\sum_{1\leq n\leq T}e_p(an^{-1})$ for real $T$ (so the upper cutoff is $\lfloor T\rfloor$), this gives the identity

\begin{equation*}\sum_{\substack{T_1<n\leq t\\n\ {\rm odd}}}e_p(an^{-1})
=\Sigma(t;a)-\Sigma(T_1;a)-\Sigma(t/2;a2^{-1})+\Sigma(T_1/2;a2^{-1}).\tag{34}\end{equation*}
The integer lengths in these four sums lie between $N/2$ and $2N$, so they satisfy (23). Equation (22) bounds their total by $M=O(Nx\ell^3/(\log N)^{3/2})$. For every frequency $1\leq h\leq(p-1)/2$, the twist $hv2^{-1}$ is nonzero, so this bound applies to the half-residue points. Their number is at most $N$. Equation (32) therefore bounds each parity partial sum by $O(N(x^{2/3}\ell^2/\log N+p^{-1/3}))$. Since $\log N\leq x$, $x\leq p$, and $\ell\geq1$ eventually, the second term is absorbed by the first. Abel summation against $1/n$ proves (33). All constants are uniform in $v$ and the chosen subinterval.

\subsection{Summing the rows}
By (9), interchange the two sums in (27). For each odd $v\leq B$, bound the weighted row over $Z<n\leq U$. Below $Y$, its harmonic mass is $O(x^{3/4})$. Put $W=\lfloor\sqrt p/2\rfloor$ and partition $Y<n\leq W$ into dyadic bins, allowing a final partial bin. Each bin has lower endpoint $N\geq Y$ and $2N\leq\sqrt p$, so (33) applies. If $j_0=\log_2Y$, then

\begin{equation*}\sum_{j=j_0}^{\lfloor\log_2p\rfloor}\frac{x^{2/3}\ell^2}{\log(2^j)}
\ll x^{2/3}\ell^3.\tag{35}\end{equation*}
The remaining denominators between $W$ and $U=\sqrt p\,x^4$ have harmonic mass $O(\ell)$, since $W\geq\sqrt p/4$ eventually. Finally, $\sum_{\substack{v\leq B\\v\ {\rm odd}}}1/v\ll\log B\ll\ell^2$. It follows that

\begin{equation*}|T_{\rm small}|\ll \ell^2x^{3/4}+\ell^5x^{2/3}+\ell^3
=O(\ell^2x^{3/4}).\tag{36}\end{equation*}
The last step uses $\ell^3=o(x^{1/12})$. The trivial estimate below $Y$ is the largest contribution with these parameters. Only dyadic bins with upper endpoint at most $\sqrt p$ use (22).

\section{The large numerators}
\subsection{Discrepancy controlled by Fourier energy}
We first prove an elementary estimate for points $z_1,\ldots,z_L\in[0,1)$, allowing repetitions and zero. Write $\Sigma_h=\sum_j e(hz_j)$. There is an absolute constant $C_*$ such that

\begin{equation*}\left|\sum_j(2\mathbf{1}_{[0,1/2)}(z_j)-1)\right|
\leq C_*L^{1/3}\left(\sum_{h\geq1}\frac{|\Sigma_h|^2}{h^2}\right)^{1/3}.\tag{37}\end{equation*}
For completeness, suppose $L>0$, put $F(t)=L^{-1}\#\{j:z_j<t\}$ and $G(t)=F(t)-t$, and extend $G$ periodically from $[0,1]$. Its endpoint values are zero, it decreases with slope $-1$ between jumps, and all jumps are upward. Let $g=G-\int_0^1G$. Integration of the step function gives, for $h\ne0$, $\widehat g(h)=\overline{\Sigma_h}/(2\pi ihL)$. Parseval therefore yields

\begin{equation*}\int_0^1g(t)^2\,dt=\frac1{2\pi^2L^2}\sum_{h\geq1}\frac{|\Sigma_h|^2}{h^2}.\tag{38}\end{equation*}
The range of $G$, including one-sided limits, has length at most one. If $M$ is the supremum of $|g|$, then $M\leq1$. At a positive maximum, the slope restriction forces $g(t_0+s)\geq M-s$ for $0<s<M$; at a negative minimum the corresponding inequality holds backwards. Integrating the resulting triangle gives $M^3\leq3\int g^2$. Finally, $2LF(1/2)-L=2L(g(1/2)-g(0))$ has absolute value at most $4LM$. This proves (37), with $C_*=4(3/(2\pi^2))^{1/3}<3$. The case $L=0$ is immediate.

\subsection{A bound for one column}
Fix powers of two $N,V\geq2$ and an odd integer $n$ with $N<n\leq2N<p$. Let $J$ be an interval of odd integers in $(V,2V]$. For $1\leq h\leq N/2$ define

\begin{equation*}s_n(h)=\min([hc_n]_n,n-[hc_n]_n),\tag{39}\end{equation*}
\begin{equation*}\Gamma_n=\frac2N+\sum_{1\leq h\leq N/2}\frac1{h^2}
\min\!\left(1,\frac{N^2}{V^2s_n(h)^2}\right).\tag{40}\end{equation*}
Since $h<n$ and $c_n$ is a unit modulo $n$, one has $1\leq s_n(h)<N$. Halving residues modulo the odd integer $n$ expresses $\epsilon_n(v)$ as the half-interval sign of $z_v=[2^{-1}vc_n]_n/n$, including the zero residue. Consecutive odd values of $v$ give an arithmetic progression of these points with step $c_n/n$. A geometric sum bounds its $h$th exponential sum by $\min(L,n/(2s_n(h)))\leq\min(L,N/s_n(h))$, where $L\leq V$ is the length of $J$. The latter, coarser majorant is the one used in (40) and in Lean. Frequencies above $N/2$ contribute at most $2V^2/N$ to the energy.

Apply (37) to every initial segment of $J$, and then use Abel summation with $1/v<1/V$. The result is

\begin{equation*}\left|\sum_{v\in J}\frac{\epsilon_n(v)}v\right|\leq3\Gamma_n^{1/3}.\tag{41}\end{equation*}
The needed link to divisors is particularly simple. If $s=s_n(h)$, then $hc_n\equiv s$ or $-s$ modulo $n$. Since $pc_n\equiv-1$ modulo $n$,

\begin{equation*}n\mid sp+h\quad\mathrm{or}\quad n\mid sp-h.\tag{42}\end{equation*}
\subsection{Splitting by the number of prime factors}
Let $\omega(n)$ count distinct prime factors and $\Omega(n)$ count prime factors with multiplicity. Put $a_x=1+2x/\log2$. Let $D_\sigma(h,s)$ be the set of odd integers $n\in(N,2N]$ that divide $sp+\sigma h$. The relevant weighted divisor energy is

\begin{equation*}K_{N,V}=\sum_{h=1}^{N/2}\frac1{h^2}\sum_{s=1}^{N}
\min\!\left(1,\frac{N^2}{V^2s^2}\right)
\sum_{\sigma=\pm1}\ \sum_{n\in D_\sigma(h,s)}\frac1n.\tag{43}\end{equation*}
\textbf{Lemma 3.} For every nonnegative integer $r$,

\begin{equation*}K_{N,V}\leq\frac{12a_x^r}{V}+8(1+\log(2N))2^{-r}.\tag{44}\end{equation*}
\textit{Proof.} Split denominators according to $\omega(n)\leq r$ or $\omega(n)>r$. Fix $h,s,\sigma$ in the first part. The integer $Q=sp+\sigma h$ is positive and less than $p^2$. A divisor $n$ of $Q$ with at most $r$ distinct prime factors is determined by at most $r$ prime-power components, drawn from $\{q^e:q\ {\rm prime},\,1\leq e\leq v_q(Q)\}$. This set has $\Omega(Q)$ elements. Ordering the components and padding with ones gives an injection into tuples of length $r$, so their number is at most

\begin{equation*}(1+\Omega(Q))^r\leq(1+2\log p/\log2)^r=a_x^r.\tag{45}\end{equation*}
Each denominator contributes less than $1/N$. Using $\sum_{h\geq1}h^{-2}<2$ and $\sum_{s\geq1}\min(1,A^2/s^2)\leq3A$ gives the first term in (44).

For the second part, fix $h,\sigma$ and interchange the $s$ and $n$ sums. A given $n\in(N,2N]$ divides $sp+\sigma h$ for at most one $s\in[1,N]$: two solutions would imply $n\mid s-s'$, which is impossible. Drop the minimum weight. The elementary identity $2^{\omega(n)}=\sum_{d\mid n}\mu_{\rm M}(d)^2$, where $\mu_{\rm M}$ is the M\"obius function, gives

\begin{equation*}\sum_{n\leq T}2^{\omega(n)}\leq T(1+\log T).\tag{46}\end{equation*}
It follows that $\sum_{N<n\leq2N,\ \omega(n)>r}1/n\leq2(1+\log(2N))2^{-r}$. Summing over $h$ and the two signs proves (44). The high-$\omega$ denominators are counted once for fixed $h,\sigma$, rather than separately for every integer $sp+\sigma h$.

\subsection{From cells to the whole middle range}
Let $D$ be any subset of the odd integers in $(N,2N]$, and for $n\in D$ let $J_n$ be any interval of odd integers in $(V,2V]$. H\"older's inequality with measure $1/n$, followed by (41), (42), and (44), gives

\begin{equation*}\sum_{n\in D}\frac1n\left|\sum_{v\in J_n}\frac{\epsilon_n(v)}v\right|
\leq3\left(\frac2N+\frac{12a_x^r}{V}+8(1+\log(2N))2^{-r}\right)^{1/3}.\tag{47}\end{equation*}
Indeed, if $\eta_N=\sum_{N<n\leq2N,\ n\ {\rm odd}}1/n\leq1$, the left side is at most $3\eta_N^{2/3}(\sum_n\Gamma_n/n)^{1/3}$, and $\sum_n\Gamma_n/n\leq2\eta_N/N+K_{N,V}$. The divisor charging in (42) bounds each individual term of this last energy.

Now let $J_n$ be an arbitrary interval of odd integers in $(B,2n)$ for each odd $Z<n\leq U$. Partition both variables into dyadic bins. There are $O(x^2)$ cells; every denominator bin has $N>Z/2$ and $2N<p$, and every numerator bin has $V\geq B$. With the choices (25),

\begin{equation*}\frac4Z+\frac{12a_x^r}{B}+8(1+x)2^{-r}\leq x^{-9}\tag{48}\end{equation*}
for all sufficiently large $p$. To verify this, the logarithm of the middle term is at most $-16\ell^2+O(\ell)$, that of the first is at most $-64\ell^2+O(1)$, and the last term is $O(x^{1-16\log2})=o(x^{-9})$. Apply (47) to each cell to obtain the uniform estimate

\begin{equation*}\mathcal E(J):=\sum_{\substack{Z<n\leq U\\n\ {\rm odd}}}\frac1n
\left|\sum_{v\in J_n}\frac{\epsilon_n(v)}v\right|\ll\frac1x.\tag{49}\end{equation*}
This estimate allows the intervals $J_n$ to depend on $n$ and on $p$. In (26), the large-numerator pole term is bounded directly by (49). The large-numerator smooth term has the same bound: write its weight as

\begin{equation*}\frac{\theta(v/(2n))}{2n^2}=\frac{w(v/(2n))}{nv},\qquad 0\leq w(v/(2n))\leq1.\tag{50}\end{equation*}
Since $w$ is increasing, Abel summation bounds each such column by the largest weighted sum over a final segment. Choose a maximizing final segment for each $n$ and use the uniformity of (49). The small-numerator smooth term is $O(B^2/Z^2)=O(1/Z)$ by $\theta(y)\ll y$ and $\sum_{n>Z}n^{-3}\ll Z^{-2}$. The $\gamma$ term in (26) is also $O(1/Z)$ and is retained on both sides. We have proved

\begin{equation*}\Phi_{\rm mid}=T_{\rm small}+O(1/x).\tag{51}\end{equation*}
\section{Assembly of the asymptotic formula}
Combining (28), (30), (36), and (51), we obtain

\begin{equation*}|\Phi(p)|\ll\ell^4+\ell^2x^{3/4}+\ell^5x^{2/3}+\ell^3+x^{-1}
\ll\ell^2x^{3/4}.\tag{52}\end{equation*}
The last implication uses $\ell^3=o(x^{1/12})$ and $\ell^2=o(x^{3/4})$. The reduction (20) then gives

\begin{equation*}S(p)-\frac12p\log p=\frac8{\pi^2}p\bigl(\Phi(p)+O(1)\bigr)
=O(p x^{3/4}\ell^2).\tag{53}\end{equation*}
This is Theorem A. Every estimate is uniform once $p$ exceeds a single sufficiently large threshold: the rounding in (25), the ordering of the cutoffs, (48), and the range (23) all hold eventually. The proof concerns a limit through primes, so no estimate for a particular small prime is required to establish (2).

The main roles of the ingredients can be summarized as follows. The cotangent and digamma identities identify the coefficient $\frac12$. Weil's estimate controls the cotangent replacement and the long tail. Bourgain--Garaev controls small numerators in the useful dyadic denominator range. The discrepancy-energy argument and the $\omega$ split control all large numerators without a pointwise divisor bound. Their combination gives a two-sided error term, and therefore the asymptotic equivalence as well as eventual positivity.

\section{Formal proofs of the exponential-sum inputs}
The analytic proof above may read (21) and (22) as classical theorems. The Lean development also proves them, so its final conclusion is not conditional on either estimate. This section records the mathematical route and the exact restricted statement used; it is a guide to the formal dependency tree rather than a replacement for the full source of those classical arguments.

\subsection{The complete Kloosterman bound}
The proof of Weil's estimate \cite{weil} follows the finite-field and power-sum route described in Harcos's notes cited in Section 3.1. The external curve estimate uses the Bombieri--Stepanov polynomial method as presented in Iwaniec--Kowalski \cite[Chapter 11]{iwaniec-kowalski}. For nonzero $a,b$ and odd characteristic, use the curve

\begin{equation*}y^2=(X^p-X)^2-4ab.\tag{54}\end{equation*}
An attributed compatibility port of Math Inc's formal hyperelliptic point-count theorem \cite{math-inc} supplies an $O_p(p^{m/2})$ discrepancy over $\mathbb F_{p^m}$. Its hypotheses, including the non-square condition over the algebraic closure and the degree and field-size conditions, are discharged for the required extension degrees. The proof treats small cases separately.

The remaining development proves the link to Kloosterman sums. It constructs the quadratic polynomial $1+K_p(a,b)T+pT^2$ and proves its coefficient identities using finite-field traces, norms, and monic irreducible polynomials. Finite truncations of the Euler product and formal logarithmic derivatives give the extension-degree power-sum identity. No convergence assertion for an infinite analytic product is needed. Write this polynomial as $(1-\alpha T)(1-\beta T)$, so that $\alpha+\beta=-K_p(a,b)$ and $\alpha\beta=p$. Applying the curve bound to the extension-degree power sums, including the nonzero character twists, gives $|\alpha|,|\beta|\leq\sqrt p$. Their product has modulus $p$, so both have modulus $\sqrt p$, and $|K_p(a,b)|\leq2\sqrt p$. These are the reciprocal roots; the roots in the variable $T$ have modulus $p^{-1/2}$.

\begingroup\raggedright
The entry theorem is \textit{ThetaSum.completeKloostermanBound} in the module \textit{ThetaSumKloostermanPowerIdentity}. The external curve result is proved code that is compiled with the project, not a newly declared axiom.
\par\endgroup

\subsection{Prime boxes and reciprocal sums}
The formal proof of (22)--(23) develops the sum-product and weighted multilinear estimates behind the Bourgain--Garaev argument \cite{bourgain-garaev,bourgain}. Selective attributed ports of combinatorial lemmas from lean-bourgain and LeanAPAP \cite{command-master,dillies} support this part. The imported results are themselves checked proofs.

One useful intermediate result is a uniform prime-box estimate. There are absolute constants $c>0$ and $p_0$ such that, for prime $p\geq p_0$, nonzero $a$, and sets of primes $P_i\subset[1,K_i]$,

\begin{equation*}\left|\sum_{q\in P_0,\ r\in P_1,\ s\in P_2}e_p(aq^{-1}r^{-1}s^{-1})\right|
\leq R\exp\!\left(-c\frac{\log K_0\log K_1\log K_2}{(\log p)^2}\right),\tag{55}\end{equation*}
where $R=K_0K_1K_2$, provided $K_2\leq K_1\leq K_0$, $\log K_i\geq\sqrt{\log p}$, and $R\leq\sqrt p$. Reciprocal moment estimates, weighted trilinear cancellation, and all integer choices of moment order are included in the formal proof.

For an initial interval $1\leq n\leq T$, factor each integer canonically as $n=qrs\,m$, where $q\geq r\geq s$ are its three largest prime factors with multiplicity, using $1$ when too few factors exist. Write $x=\log p$, $\ell=\log x$, and $y=\log T$, and choose

\begin{equation*}\beta=C\ell x\,y^{-3/2},\quad
A=\lfloor T^{1/\ell}\rfloor,\quad B_0=\lfloor T^\beta\rfloor,\quad
H=\lfloor T^{1-\beta}\rfloor.\tag{56}\end{equation*}
Here $C$ is a sufficiently large absolute constant and $B_0$ is local to this construction. Call $n$ good when $q\geq A$, $s\geq B_0$, and $qrs\leq H$. An elementary Rankin estimate for smooth numbers and prime-window counting give, uniformly in (23),

\begin{equation*}\#\{1\leq n\leq T:n\ {\rm not\ good}\}\leq30000\beta\ell^2T.\tag{57}\end{equation*}
The checked exceptional-set argument separately covers a small largest prime, an excessively large first pair, a small third prime with bounded first pair, and an excessively large first triple. The smooth-number estimate is proved using an Euler product and Rankin's method. This avoids leaving a smooth-number theorem as an additional hypothesis.

\subsection{Exact separation of the remainder constraints}
For a good integer, the remainder satisfies both $m\leq\lfloor T/(qrs)\rfloor$ and $P^+(m)\leq s$, with $P^+(1)=1$. The formal proof separates these two comparisons by an exact finite Fourier identity, rather than by discarding a boundary strip.

For integers $0\leq u,v\leq T$, put $Q=2T+1$. Fourier inversion of the interval $[0,T]$ in $\mathbb Z/Q\mathbb Z$ yields coefficients $c_k$ such that

\begin{equation*}\mathbf{1}_{v\leq u}=\sum_{k\in\mathbb Z/Q\mathbb Z}c_k
e_Q(-k(T-u))e_Q(-kv),\qquad
\sum_k|c_k|\leq2+\log Q.\tag{58}\end{equation*}
Explicitly, $c_k=Q^{-1}\sum_{t=0}^T e_Q(kt)$. There is no wraparound: $T-u+v$ lies in $[0,2T]$ and is at most $T$ exactly when $v\leq u$. Applying (58) to the two comparisons costs at most $(2+\log(2T+1))^2$.

Ordering the three primes, their lower cutoffs, and their product cutoff can all be kept in one bounded weight on the entire prime triple. Cauchy--Schwarz in that triple turns distinct remainders $m,m'<p$ into the nonzero twist $a(m^{-1}-{m'}^{-1})$, to which (55) applies. In a box with a common remainder bound $M$, this gives a bound of the form

\begin{equation*}R\left(\sqrt M+M\exp\!\left(-c\frac{\log K_0\log K_1\log K_2}{x^2}\right)\right).\tag{59}\end{equation*}
The constant $c$ may be decreased to absorb the square root from Cauchy--Schwarz. Two Fourier coefficient sums multiply (59).

Partition each prime into bins $(2^j,2^{j+1}]$. There are at most $(1+\lfloor\log_2T\rfloor)^3$ occupied boxes. In each one, $R M\leq8T$, while $\log M\geq\beta y-\log2$. The rounded cutoffs ensure that the upper corner of every occupied box has product at most $8H\leq\sqrt p$. The formal assembly proves

\begin{equation*}\left|\sum_{\substack{n\leq T\\n\ {\rm good}}}e_p(an^{-1})\right|
\leq5400Tx^5\left(\sqrt2\,e^{-\beta y/2}
+e^{-c\log A(\log B_0)^2/x^2}\right).\tag{60}\end{equation*}
The factor $x^5$ accounts for three dyadic indices and two Fourier comparisons. The exact factorization ensures each good integer is represented once, including repeated prime factors.

\subsection{Uniform parameter verification}
In the full range (23), $x^{3/4}-\log2\leq y\leq x$. The proof verifies, eventually and uniformly in $y$, that $\beta\ell\leq1/8$, that the rounded cutoffs are at least $2$, and that

\begin{equation*}\log A\geq\frac{y}{2\ell},\qquad \log B_0\geq\frac{\beta y}{2},
\qquad \beta y\geq20\ell.\tag{61}\end{equation*}
Both lower bounds in (61) exceed $\sqrt x$ eventually. Since $c\,y( \beta y)^2/(8\ell x^2)=cC^2\ell/8$, choose $C\geq100$ with $cC^2\geq80$. The two exponentials in (60) are then at most $x^{-10}$. The remaining polynomial factor is absorbed by $\beta\ell^2T$ for large $p$. Adding (57) gives

\begin{equation*}\left|\sum_{1\leq n\leq T}e_p(an^{-1})\right|
\leq30001C\,\frac{\ell^3x}{y^{3/2}}T.\tag{62}\end{equation*}
\begingroup\raggedright
This is exactly (22). The entry theorem \textit{ThetaSum.bourgainGaraevBound} proves the restricted proposition used by the main asymptotic argument. In particular, no assumption about the bound at shorter lengths is introduced by this construction.
\par\endgroup

\section{An explicit range of positivity}\label{sec:effective}
\setcounter{equation}{0}
\renewcommand{\theequation}{B\arabic{equation}}
\renewcommand{\theHequation}{effective.\arabic{equation}}
Assume throughout this section that $p$ is prime, $x=\log p$, and $\ell=\log x\ge250$. The main term of (20) is $\pi^2x/16$. To prove Theorem B we can spend $\pi^2x/80$ of this on the absolute error. The difficulty is the sum $T_{\rm small}$ in (27). We estimate it by finding two prime factors in most denominators and using cancellation between those factors. The selection of prime factors in a short reciprocal sum is related to Vinogradov's sieve as used by Korolev \cite{korolev}. We give the constants because the starting point is part of the theorem.

\subsection{Cancellation on a pair of prime intervals}
For positive integers $k,s$, let $\mathcal A\subset(X/2,X]$ and $\mathcal B\subset(Y/2,Y]$ consist of primes less than $p$. Suppose $a>k$ for $a\in\mathcal A$, $b>s$ for $b\in\mathcal B$, and $2kX^{2k-1},2sY^{2s-1}<p$. For every $t\ne0$ in $\mathbb F_p$,
\begin{equation}
 D:=\frac1{XY}\left|\sum_{a\in\mathcal A,\ b\in\mathcal B}e_p(t/(ab))\right|
 \ \le\left(\frac{p\,k!\,s!}{X^kY^s}\right)^{1/(2ks)} .
 \label{eq:bilinear}
\end{equation}
Indeed, two $k$-tuples with equal reciprocal sums modulo $p$ have equal sums over $\mathbb Q$. Clearing their $2k$ denominators gives an integer divisible by $p$ of absolute value at most $2kX^{2k-1}<p$. In the rational equality, clear just the distinct primes and reduce modulo each one. Its multiplicity difference is divisible by that prime and has magnitude at most $k$. The tuples therefore have the same multiset, even when entries repeat.

Give the reciprocals in $\mathcal A,\mathcal B$ masses $1/X,1/Y$ and call the resulting measures $\sigma,\tau$. Both have mass at most one. The tuple count gives
$\|\sigma^{*k}\|_2^2\le k!/X^k$ and $\|\tau^{*s}\|_2^2\le s!/Y^s$, with counting measure on $\mathbb F_p$. For clarity, Jensen's inequality in the first variable gives
\[
 D^s\le \sum_u\sigma(u)\left|\sum_v\tau(v)e_p(tuv)\right|^s
 \le\sum_w\tau^{*s}(w)\left|\sum_u\alpha_u\sigma(u)e_p(tuw)\right|.
\]
Here $|\alpha_u|\le1$ and each phase removes the argument of the $s$th power before it is expanded. Jensen applies to a measure of mass at most one by assigning the missing mass to the value zero. Raise the last bound to the $k$th power and apply Jensen with $\tau^{*s}$. Choose phases at $w$ in the same way. The result is a Fourier pairing of $(\alpha\sigma)^{*k}$ with a measure bounded in modulus by $\tau^{*s}$. Cauchy--Schwarz and Parseval bound it by $\sqrt p\,\|\sigma^{*k}\|_2\|\tau^{*s}\|_2$, since multiplication by $t$ permutes frequencies. This proves \eqref{eq:bilinear}.

For each integer $x^{0.10}\le k\le x^{0.31}$ put
\[
 L_k=\frac{x}{2k-0.02},\qquad H_k=\frac{x}{2k-0.98}.
\]
Use dyadic endpoints $X$ with $L_k\le\log X\le H_k$. Then
$k\log X\ge x/2+x/(200k)$ and $(2k-1)\log X\le x-x/(100k)$. Since $\log(2k)<x/(100k)$ and $X/2>k$, these endpoints satisfy the hypotheses of \eqref{eq:bilinear}. For any orders $k,s$ in the range,
$2k\log k+2s\log s\le4x^{0.31}\log(2x^{0.31})<x^{0.69}/200$.
The two lower margins sum to at least $x^{0.69}/100$. The logarithm of the ratio inside \eqref{eq:bilinear} is therefore at most $-x^{0.69}/200$. Even allowing a root of degree $8ks\le8x^{0.62}$ gives
\begin{equation}
 \left|\sum_{a\in\mathcal A,\ b\in\mathcal B}e_p(t/(ab))\right|
 \le XY\Delta,\qquad \Delta=\exp(-x^{0.07}/1600).
 \label{eq:boxes}
\end{equation}
The relaxed root also covers the signed even moments used in the formal proof. The bound holds for arbitrary subsets of either box.

\subsection{Selecting the primes}
Consider the primes $e^{L_k+1}<q\le e^{H_k-1}$. Rounding $q$ up to a dyadic endpoint places it in an allowed box, because $\log 2<1$. Different orders give disjoint windows, since $H_{k+1}<L_k$. We claim that the reciprocal mass in the inner window is at least $0.47/k$.

Here is an elementary estimate that keeps track of the endpoints. For an integer $N\ge1$ write $\psi_0(N)=\sum_{d\le N}\Lambda(d)$, with $\Lambda$ the von Mangoldt function. The factorial identity
$\log(N!)=\sum_{d\le N}\Lambda(d)\lfloor N/d\rfloor$ gives
\[
 \log N-1\le\sum_{d\le N}\frac{\Lambda(d)}d\le\log N+6.
\]
For the lower bound use $\log(N!)\ge N\log N-N$. For the upper bound the floor error is at most $\psi_0(N)\le6N$. Indeed $\psi_0(2m)-\psi_0(m)\le\log\binom{2m}{m}\le2m\log2$ by prime valuations, and summing up to the next power of two gives $\psi_0(N)\le4N\log2$.

Write $L=L_k,H=H_k,A=\lfloor e^{L+1}\rfloor,C=\lfloor e^{H-1}\rfloor$. Subtract the bounds at $C$ and $A$. Since $\log C\ge H-2$ and $\log A\le L+1$, the difference is at least $H-L-10$. Each prime $q\le\sqrt C$ contributes at most $\log C$ in total to $\sum_{q^j\le C,\,j\ge2}\log q$. The prime powers in $(A,C]$ thus cost at most $\sqrt C\log C/e^{L+1}\le1$ in the weighted difference, using $100\le L$, $L+3\le H\le3L/2$. It follows that
\[
 H\sum_{e^{L+1}<q\le e^{H-1}}\frac1q\ \ge\ H-L-11
 \qquad(q\text{ prime}).
\]
Now $(H-L)/H=0.96/(2k-0.02)\ge0.48/k$ and $11/H\le22k/x<0.01/k$, proving the claim. The harmonic sum of the orders is at least $0.21\ell-\log2$, by integrating $1/t$ between the rounded endpoints. The quantity $0.47(0.21\ell-\log2)-(4\log\ell+2.01)$ is positive at $250$ and increasing thereafter. Add the primes one at a time until their total mass first reaches $4\log\ell+2$. Each prime exceeds $100$, so the selected set $P$ satisfies
\begin{equation}
 4\log\ell+2\le\lambda:=\sum_{q\in P}q^{-1}\le4\log\ell+2.01,
 \qquad q\le\exp(x^{0.90})\quad(q\in P).
 \label{eq:mass}
\end{equation}

\subsection{A reciprocal estimate with a real endpoint}
Put $g=x/(1000\ell^2)$ and $T_{\min}=e^g$. For real $T_{\min}\le T<p$ and $p\nmid v$ we prove
\begin{equation}
 \left|\sum_{1\le n\le T}e_p(v/n)\right|
 \le\frac{3}{4}\,\frac{1+\log\ell}{\ell^4}\,T .
 \label{eq:recip}
\end{equation}
The upper summation index is $\lfloor T\rfloor$.
Let $r=2\lceil4\lambda\rceil$. For $Y\ge0$, the number of positive integers up to $Y$ avoiding $P$ is at most
\[
 Y(e^{-\lambda}+e^{-2\lambda})+(1+\#P)^r .
\]
Indeed, truncate inclusion--exclusion at even degree $r$. Replacing each floor by its real argument costs at most one per subset. For the resulting independent divisibility probabilities the full product is at most $e^{-\lambda}$. The next elementary symmetric sum bounds the truncation error by $\lambda^{r+1}/(r+1)!\le(e/8)^{r+1}<e^{-2\lambda}$. Counting those integers with exactly one selected factor, with multiplicity, uses the same bound at $Y=T/a$ for $a\in P$. Thus the number with fewer than two factors is at most
\[
 (1+\lambda)T(e^{-\lambda}+e^{-2\lambda})+(1+\#P)^{r+1}.
\]

Every remaining $n$ has a unique representation $n=abm$ obtained by removing its two largest selected factors, including repeats. Let $M(m)$ be the largest selected factor of $m$, or zero if it has none. For fixed $m$ the restrictions on $a,b\in P$ are exactly
\[
 M(m)\le b,\qquad b\le a,\qquad b\le\left\lfloor\frac{\lfloor T\rfloor}{am}\right\rfloor .
\]
The first is a restriction of the second prime set. Apply the integer comparison formula (58) with modulus $2p+1$ to each of the last two. The right-hand sides depend only on $a$ for fixed $m$, so every Fourier term has separate weights in $a$ and $b$. A subset estimate valid on all rectangles bounds complex weights of modulus at most one with a factor of $16$. Indeed, in each variable express the positive and negative parts of the real and imaginary parts as integrals of indicators of level sets. This costs four per variable. It follows from \eqref{eq:boxes} that a pair of boxes contributes at most
$16XY\Delta(2+\log(2p+1))^2$ for each $m$, with nonzero twist $v/m$. At most $4T/(XY)$ values of $m$ occur since $a>X/2$ and $b>Y/2$. There are at most $3x$ dyadic endpoints, as every endpoint is less than $p$. After division by $T$ the whole contribution is at most $2304x^4\Delta$.

We record the arithmetic absorbing the two errors. For $\ell\ge250$,
\[
 e^{0.10\ell}>2000\ell^2(70\log\ell+50),\qquad
 e^{0.07\ell}>16000\ell .
\]
Both hold at $250$ (use $e^{25}>7\cdot10^{10}$, $e^{17.5}>3\cdot10^7$, $\log250<5.53$), and their left-to-right ratios increase by logarithmic differentiation. By \eqref{eq:mass}, $r\le32\log\ell+19$ and $\log(1+\#P)\le2x^{0.90}$. The first inequality gives $(r+1)\log(1+\#P)<g/2$ and $g/2>5\log\ell$. Thus the floor error costs at most $T/\ell^5$. The second gives $x^{0.07}/1600>10\ell>\log2304+4\ell+5\log\ell$, so the sum over boxes also costs at most $T/\ell^5$. Finally $e^{-\lambda}\le1/(7\ell^4)<1/10$, and
\[
 (1+\lambda)(e^{-\lambda}+e^{-2\lambda})+2\ell^{-5}
 \le\ell^{-4}\!\left[\frac{1.1}{7}(4\log\ell+3.01)+\frac2\ell\right]
 \le\frac{3(1+\log\ell)}{4\ell^4}.
\]
This proves \eqref{eq:recip}.

\subsection{From reciprocal sums to the sign}
Fix an odd $u\le B$, with $B$ as in (25). For $2T_{\min}\le T\le U$, subtraction of the even terms uses \eqref{eq:recip} at $T$ and $T/2$, both within its stated range. Thus for each nonzero twist $v$ the odd reciprocal prefix has absolute value at most $(9/8)T(1+\log\ell)/\ell^4$.

For odd $n$ put $z=[u(2n)^{-1}]_p$. By (9) and (31) the sign in (27) is the negative of $F(z)=2\mathbf1_{[0,L)}(z)-1$, where $L=(p+1)/2$. Put $H=\lceil32\ell^3\rceil$, $W=\lceil p/H\rceil$. On $\mathbb Z/p\mathbb Z$ an upper bound for $F(z)$ is
\[
 Q(z)=\frac2W\sum_{j=0}^{W-1}\mathbf1_{[0,L+W)}(z+j)-1 .
\]
Indeed all the shifts of $z\in[0,L)$ stay in the enlarged interval. Also $-F(z)=F(-z)$ at nonzero residues, giving an upper bound for the opposite sign by reflection. The sampled residues are nonzero since $u\le B<p$, $n\le U<p$. The mean of $Q$ is $(1+2W)/p\le2/H+3/p\le1/(4\ell^3)$.

For a nonzero frequency $h$, put $d=\min(h,p-h)$ using $1\le h<p$. Before doubling, the normalized Fourier coefficient of the averaged indicator has magnitude bounded by both $1/(2d)$ and $H/(4d^2)$. To see this, use the geometric sum bound $1/|\sin(\pi h/p)|\le p/(2d)$ for each interval and the trivial bound $W$ for the shift sum. Since $p/W\le H$, the second bound follows by using both geometric estimates. Summing the first for $d\le H$ and the second for $d>H$, with both frequency signs, gives at most $2+\log H$. Hence the nonconstant coefficient mass of $Q$ is at most $8(1+\log\ell)$. All nonzero frequencies give nonzero twists. The odd reciprocal prefix bound, applied also after reflection, now gives
\begin{equation}
 \left|\sum_{\substack{1\le n\le T\\n\ {\rm odd}}}-\lambda_p(un^{-1})\right|
 \le \delta T,\qquad
 \delta=\frac1{4\ell^3}+\frac{9(1+\log\ell)^2}{\ell^4}.
 \label{eq:sign}
\end{equation}

\subsection{The error in the original normalization}
Set $a=\lceil2e^g\rceil$, $b=\lfloor U\rfloor$. From (25), $\log Z\le64\ell^2+2\log2<g$ and $g+\log3<x/2$, so $Z<a\le b$. Up to $a$ we use the trivial bound for the sign. The odd harmonic sum there is at most $3/2+\tfrac12\log a\le g$. Above $a$ use \eqref{eq:sign} and discrete Abel summation. The two endpoint terms together cost at most $2\delta$, and the interior terms cost at most $\delta(1+\log b)$. Since $3+\log b\le3+x/2+4\ell\le0.51x$ and the odd harmonic sum up to $B$ is at most $17\ell^2$, (27) gives
\begin{align*}
 |T_{\rm small}|/x
 &\le 0.017+17(0.51)\left(\frac1{4\ell}
                 +\frac{9(1+\log\ell)^2}{\ell^2}\right)
 <0.081 .
\end{align*}
The second term is below $0.064$ at $250$ and decreases thereafter.

For completeness, the following finite bounds specify the constants used from the earlier reduction. Write $G=\pi^2S(p)/(8p)$. With the rounded cutoffs of (25), they give
\begin{equation}
\begin{aligned}
 |G-\pi^2x/16-\mu-\Phi|&\le21x^2(1+x)/\sqrt p+8+C_M,\\
 |\Phi_{\rm head}|&\le67(\mu+33)\ell^4,\\
 |\Phi_{\rm mid}-T_{\rm small}|&\le(6/(\log2)^2+\pi^2/24+\gamma/2)/x,\\
 |\Phi_{\rm tail}|&\le65(\gamma+2)/x ,
\end{aligned}
\label{eq:finite}
\end{equation}
where $C_M=\tfrac12+\log2+\sum_{n\ge1}n^{-3/2}\le5$. In the first line, the bounded remainder in the harmonic-to-digamma comparison costs at most $4$ by (15)--(17). The column error in the cotangent comparison costs at most $4$ by summing $1/n^2+2/p$. The remaining row error is at most $(1+x)/p$ times the uniform completion bound. Keeping the geometric-series factors in (24) gives $1+2(1+x)(1+2\sqrt p(1+x))\le21\sqrt p\,x^2$ for the odd intervals used here. This proves the first line with $|M(p)-\pi^2x/16|\le C_M$. For the head, sum (28) using $\log Z\le66\ell^2$. For the middle, each term on the left of (48) is at most $x^{-9}/3$. For the first use $Z\ge e^{64\ell^2}$. For the second use $a_x\le4x$ and $\log12+(16\ell+1)(\ell+\log4)-32\ell^2<-9\ell-\log3$. For the third use $8(1+x)2^{-r}\le16x^{1-16\log2}$. These inequalities hold throughout $\ell\ge250$. Thus (47) costs at most $3/x^3$ per cell. Each variable has at most $x/\log2$ bins here: the largest numerator is below $2U$, and $4U<p$. Applying this bound once to the pole and once to (50) gives $6/(x(\log2)^2)$. The small regular part and constant in (26) contribute at most $(\pi^2/24+\gamma/2)/Z$, with $Z\ge x$. For the tail, use the same completion bound in (29), bounding the nonexceptional rows by $(\gamma+2)21\sqrt p\,x^2(1+\log(2p))/U$ and the exceptional numerator by $2(\gamma+2)/p$. Section~\ref{sec:verification} identifies the pointwise proofs of these bounds. Their domain requirements are $\ell\ge100$, $Z\le\lfloor U\rfloor$, and $U<p/2$, all of which follow from (25) at $\ell\ge250$.

Finally $21x^2(1+x)/\sqrt p\le1$, $0<\mu<2$, and $x=e^\ell>10^6\ell^4$. Substitution in \eqref{eq:finite} shows that $|G-\pi^2x/16-T_{\rm small}|\le2345\ell^4+237\le0.01x$. The total error is at most $0.091x<\pi^2x/80$. Hence $G>\pi^2x/20$, or $S(p)>(2/5)p\log p$, as asserted. \hfill\rule{0.65em}{0.65em}

\section{Formal statements and verification}\label{sec:verification}
\subsection{The two floor-sum statements}
\begingroup\raggedright
The entry module for Theorem A is \path{Maths/ThetaSumAsymptoticProved.lean}. Its theorem \path{ThetaSum.theta_sum_floor_asymptotic} displays both sums in (1), the rational quotient $hj/p$ and its natural-number floor, followed by the asymptotic estimate (2). Here the quotient is nonnegative, so the natural-number floor is the usual floor. The shorter theorem \path{ThetaSum.asymptoticFormula} uses the named definition of $S$.
\par\endgroup

The limit along primes is implemented as the intersection of the at-infinity filter with the principal filter of prime numbers. Infinitude of primes gives its nontriviality in \path{ThetaSum.primeFilter_neBot}. The same module proves Corollary 2 as \path{ThetaSum.theta_sum_growth_conjecture}.

\noindent The entry module for Theorem B is \path{Maths/ThetaSumExplicitThreshold.lean}. Its declaration \path{ThetaSum.theta_sum_floor_explicit_two_fifths} displays the same double sum. The only hypotheses are that $p$ is prime and that $250\le\log(\log p)$. The declaration \path{ThetaSum.theta_sum_explicit_two_fifths} states the result using $S$.

\subsection{A map for checking the proof}
\begingroup\raggedright
For the reduction in Section 2, useful entry declarations are \textit{S\_\allowbreak{}eq\_\allowbreak{}cotangent\_\allowbreak{}matrix}, \textit{rpsi\_\allowbreak{}eq\_\allowbreak{}harmonicPsi}, \textit{sum\_\allowbreak{}rpsi\_\allowbreak{}grid}, \textit{poleColumn\_\allowbreak{}eq\_\allowbreak{}digamma\_\allowbreak{}and\_\allowbreak{}tail}, and \textit{normalized\_\allowbreak{}S\_\allowbreak{}fluctuation\_\allowbreak{}reduction}. The formal digamma function is linked to the derivative of the real log-gamma function and to its harmonic series; it is not an arbitrary function satisfying assumed identities.
\par\endgroup

\begingroup\raggedright
The background Hardy--Dedekind identity in Section 1.1 is \textit{ThetaSum.F\_\allowbreak{}eq\_\allowbreak{}dedekind\_\allowbreak{}prime} in \textit{Maths/ThetaSumHardy.lean}. The main proof uses the cotangent reduction described above.
\par\endgroup

\begingroup\raggedright
For Sections 4--5, the main declarations include \textit{half\_\allowbreak{}count\_\allowbreak{}le\_\allowbreak{}spectral\_\allowbreak{}energy}, \textit{oddInterval\_\allowbreak{}column\_\allowbreak{}bound}, \textit{cell\_\allowbreak{}oddIntervals\_\allowbreak{}bound}, \textit{largeNumerators\_\allowbreak{}bound\_\allowbreak{}of\_\allowbreak{}budget}, and \textit{OmegaCounting.prime\_\allowbreak{}divisorEnergy\_\allowbreak{}le}. The modules \textit{ThetaSumActualHead}, \textit{ThetaSumActualMiddle}, \textit{ThetaSumActualRanges}, \textit{ThetaSumActualTail}, and \textit{ThetaSumActualSmallNumerators} connect the estimates to the actual sums and rounded cutoffs. Some explicit numerical constants in the formal development are deliberately coarser than those in informal working notes; the stated error scale is the same.
\par\endgroup

\begingroup\raggedright
For Section 7, the main entry modules are \textit{ThetaSumKloostermanPowerIdentity}, \textit{ThetaSumPrimeBoxCancellationProved}, \textit{ThetaSumIntegerComparisonFourier}, \textit{ThetaSumConstrainedPrimeBox}, \textit{ThetaSumGoodSumLogBound}, and \textit{ThetaSumBourgainGaraevProved}. Full names begin with \textit{Maths.} when used as Lean imports. The declaration audit lists the intermediate theorems in dependency order.
\par\endgroup

\begingroup\raggedright The modules for Section~\ref{sec:effective} have the prefix \path{Maths.ThetaSumExplicitThreshold}. The suffixes \path{Boxes}, \path{PrimeMass}, and \path{Selection} cover \eqref{eq:boxes}--\eqref{eq:mass}. The suffixes \path{Sieve}, \path{Factors}, \path{Rectangles}, \path{Pairs}, and \path{Reciprocals} lead to \eqref{eq:recip}. The remaining analytic steps use \path{Smoothing}, \path{Fourier}, \path{Prefixes}, and \path{Transfer}. In particular, the pointwise declaration \path{ThetaSum.explicit_threshold_transfer} proves the $x/100$ allowance in the original normalization. Its inputs for \eqref{eq:finite} are \path{normalized_S_fluctuation_reduction}, \path{actualDigammaHead_bound}, \path{actual_digamma_middle_transfer}, and \path{actualDigammaTail_bound_of_weil}, all in the namespace \path{ThetaSum}.

\par\endgroup

\subsection{Verification record}
Both proofs use Lean 4.33.1 and Mathlib v4.33.1 \cite{lean}. The October 2026 verification of Theorem A included an axiom audit of 1,020 declarations, a fresh kernel replay, and an isolated rebuild of its local transitive sources. On 30 November 2026 the project build also checked Theorem B. Its separate audit covers 24 declarations, including both final statements. A kernel replay checked 17 modules against their imports, including the bilinear estimate, the finite range and Weil estimates, and the 14 explicit-threshold modules. In both audits the reported dependencies are subsets of \textit{propext}, \textit{Classical.choice}, and \textit{Quot.sound}.

The companion archive \path{theta_sum_verification.zip} contains the Lean sources for both theorems, the pinned dependency versions, a source manifest, and both declaration audits. To reconstruct the external curve dependency and build the proof, run the following from the extracted archive root.

\begin{quote}\footnotesize
\begin{verbatim}
python bootstrap_external.py
lake exe cache get
lake build
lake env lean experiments/codex/AsymptoticFormalizationAudit.lean
lake env lean experiments/codex/ExplicitThresholdAudit.lean
python verify_sources.py
\end{verbatim}
\end{quote}
The first command reconstructs nine upstream files at the pinned commit. The two Lean audits report the assumptions of the named declarations. The last command verifies file hashes. The archive README also gives the separate replay commands and a direct calculation of Table~\ref{tab:numerical}.

\subsection{Attribution and external sources}
The arithmetic sum and motivating conjectures are due to Berndt, Bhat, Meyer, Xie and Zaharescu \cite{bbmxz}. The exponential-sum ingredients are classical results of Weil and Bourgain--Garaev \cite{bourgain-garaev,bourgain,weil}; Harcos's notes and \cite{iwaniec-kowalski} describe the routes used for the Weil input. The present project assembles the asymptotic argument above and formalizes it, with attribution to the external formal developments used for those inputs.

The Math Inc curve development \cite{math-inc} was ported from Lean/Mathlib v4.26.0-rc2 to v4.33.1. The cited upstream commit contains no licence file. The companion archive records the upstream location, file hashes and compatibility edits. Its bootstrap retrieves the files directly from upstream and reconstructs the checked versions.

The selective ports from lean-bourgain and LeanAPAP retain their Apache-2.0 licences and source attribution. The bibliography and the archive identify the exact commits \cite{command-master,dillies}.

\end{document}